\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,tikz}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\hypersetup{pdftitle={Symmetry breaking in the planar vertex index},
 pdfauthor={Robert Barritz},pdfsubject={Preprint, Version 1, 28 October 2026},
 pdfkeywords={vertex index, convex geometry, symmetric convex body, enclosing polygon}}
\ifdefined\pdfgentounicode
 \input{glyphtounicode}\pdfgentounicode=1
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\conv}{\operatorname{conv}}

\newcommand{\Kzero}{K_0}
\newcommand{\gam}{\gamma}
\PaperTitle{Symmetry breaking in the planar vertex index}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{28 October 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
The vertex index of an origin-symmetric convex body minimizes the sum of
the gauges of the vertices of a finite enclosing polytope. We give a rational
planar octagon for which an asymmetric quadrilateral is cheaper than every
centrally symmetric finite enclosing polygon, even when its center may move.
The quadrilateral costs \(49115/9016\), whereas the exact centered minimum is
\((134+4\sqrt{1110})/49\). The centered lower bound has a computer-assisted
proof: polarity reduces all centered quadrilaterals to ten parameter domains,
and a complete exact cell calculation leaves one geometric edge whose
minimum follows from a square identity. An explicit \(\ell_{8192}\) construction
extends the strict separation to a smooth strictly convex body.
\end{abstract}
\PaperAssuranceStatus{The results are candidate results under AIM-R v2.6
Accepted \cite{AIMR}, supported by the proofs and exact finite certificates
below and recorded adversarial AI component and manuscript review, with a
separate exposition reconstruction audit.
The established-status threshold has not been met.}

\section{Introduction and results}
Let \(K=-K\subset\R^2\) be a convex body with \(0\in\operatorname{int}K\),
and write \(N_K(x)=\inf\{t>0:x\in tK\}\) for its gauge.
For a polygon \(P\) let \(\operatorname{vert}P\) denote its distinct actual
extreme vertices, and put
\[
 \Phi_K(P)=\sum_{p\in\operatorname{vert}P}N_K(p).
\]
The vertex index introduced by Bezdek and Litvak \cite{BL} is
\begin{equation}\label{eq:V}
 V(K)=\inf\{\Phi_K(P):K\subset P,\ P\text{ a finite convex polygon}\}.
\end{equation}
This agrees with the definition allowing arbitrary finite point lists:
discarding non-extreme points preserves containment and cannot increase cost.
Two natural restrictions are
\begin{align}
 W(K)&=\inf\{2(N_K(u)+N_K(v)):
       K\subset\conv\{\pm u,\pm v\},\ u,v\text{ independent}\},\label{eq:W}\\
 S(K)&=\inf\{\Phi_K(P):K\subset P,\ P\text{ centrally symmetric}
                          \text{ about some point}\}.\label{eq:S}
\end{align}
Thus \(V(K)\le S(K)\le W(K)\). We ask whether the symmetry of \(K\)
allows one to impose symmetry on the enclosing polygon without increasing
the infimum. The following example gives a negative answer.

\begin{theorem}\label{thm:main}
Let
\begin{equation}\label{eq:body}
 \Kzero=\conv\{\pm(1,0),\ \pm(4/5,4/5),\ \pm(0,1),\ \pm(-4/5,3/5)\}.
\end{equation}
Set \(U=49115/9016\) and \(\gam=(134+4\sqrt{1110})/49\). Then
\[
 V(\Kzero)\le U<\gam=W(\Kzero)=S(\Kzero).
\]
In particular, an explicit asymmetric quadrilateral is cheaper than every
centrally symmetric finite enclosing polygon, with any center.
The centered minimum \(W(\Kzero)\) is attained.
\end{theorem}

The displayed upper enclosure costs approximately \(5.44753771\),
and \(\gam\approx5.45442143\). Their difference is approximately
\(0.00688372\). We do not determine the unrestricted value
\(V(\Kzero)\).

Bezdek and Litvak \cite[Theorem 4.1]{BL} give planar bounds
\(4\le V(K)\le6\) and determine the value for a Euclidean disk.
Gluskin and Litvak \cite{GL} study a different asymmetry functional of
polytopes and use it to obtain vertex-index lower bounds.
The affine-regular hexagon calculation in \cite{Hexagon} has \(V=W\),
with both centered and noncentral minimizing quadrilaterals.
Theorem~\ref{thm:main} concerns a strict separation of the values, so it
addresses a stronger obstruction than the existence of an asymmetric
optimizer for a symmetric body.

The construction also survives smoothing. In Section~\ref{sec:smooth}
we define an explicit smooth strictly convex symmetric body \(K_p\), with
\(p=8192\), satisfying \(V(K_p)<S(K_p)\). The proof uses quantitative norm
comparison with \(\Kzero\), rather than a numerical smoothing experiment.

Here is the proof mechanism. Section~\ref{sec:witness} checks a rational
enclosure directly. Sections~\ref{sec:reduction}--\ref{sec:exact} solve the
centered comparison problem: two supporting strip normals lie on the boundary
of the polar octagon; signs and interchange reduce them to ten compact
domains. On each active-gauge cell a proposed lower-bound inequality is
bilinear and has a boundary minimum. Exact edge quadratics certify every
case except two orientations of one edge, on which a square identity gives
\(\gam\). Section~\ref{sec:symmetric} then treats all symmetric polygons
by vertex counting and recentering.

\section{The octagon and a rational enclosure}\label{sec:witness}
The origin is interior to \(\Kzero\), since the coordinate diamond is contained
in it. Its polar \(L=\Kzero^\circ\) has the following counterclockwise vertices:
\begin{equation}\label{eq:polar}
\begin{aligned}
 l_0&=(-1,-1/4),& l_1&=(-1/4,-1),\\
 l_2&=(1/2,-1),& l_3&=(1,-1/3),\\
 l_4&=(1,1/4),& l_5&=(1/4,1),\\
 l_6&=(-1/2,1),& l_7&=(-1,1/3).
\end{aligned}
\end{equation}
Each listed form equals one at the endpoints of a consecutive edge of
\(\Kzero\), and is at most one at all its vertices. In particular,
\begin{equation}\label{eq:gauge}
 N_{\Kzero}(x,y)=\max\{|x+y/4|,\ |x/4+y|,\ |x/2-y|,\ |x-y/3|\}.
\end{equation}

\begin{proposition}\label{prop:upper}
The quadrilateral with cyclic vertices
\begin{equation}\label{eq:uppervertices}
\begin{aligned}
 p_0&=(340/483,195/161),& p_1&=(-20/21,5/7),\\
 p_2&=(-15/14,-15/14),& p_3&=(60/49,-45/49).
\end{aligned}
\end{equation}
contains \(\Kzero\) and has cost \(U=49115/9016\).
\end{proposition}
\begin{proof}
The four vertices are successive intersections of the halfplanes
\(a_i\cdot x\le1\), where
\[
 a_0=(1,11/45),\quad a_1=(-3/10,1),\quad
 a_2=(-1,1/15),\quad a_3=(1/15,-1).
\]
Each \(a_i\) lies on \(\partial L\); hence all four halfplanes contain
\(\Kzero\). Direct substitution shows that the intersections in
\eqref{eq:uppervertices} satisfy all four inequalities and form a strictly
convex quadrilateral. Formula~\eqref{eq:gauge} gives
\[
 N_{\Kzero}(p_0)=\frac{670}{483},\quad
 N_{\Kzero}(p_1)=\frac{25}{21},\quad
 N_{\Kzero}(p_2)=\frac{75}{56},\quad
 N_{\Kzero}(p_3)=\frac{75}{49}.
\]
Their sum is \(U\), and
\begin{equation}\label{eq:rationalgap}
 \frac{109}{20}-U=\frac{111}{45080}>0.
\end{equation}
The opposite-vertex sums \(p_0+p_2\) and \(p_1+p_3\) are unequal, so this
quadrilateral is not centrally symmetric about any point.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.75]
 \draw[gray!50,->] (-1.48,0)--(1.49,0) node[right] {\(x\)};
 \draw[gray!50,->] (0,-1.37)--(0,1.42) node[above] {\(y\)};
 \filldraw[fill=gray!20,draw=black]
 (-1,0)--(-.8,-.8)--(0,-1)--(.8,-.6)--(1,0)--(.8,.8)--(0,1)--(-.8,.6)--cycle;
 \draw[thick,dashed] ({340/483},{195/161})--({-20/21},{5/7})--({-15/14},{-15/14})--({60/49},{-45/49})--cycle;
 \foreach \x/\y/\label/\where in {0.7039/1.2112/p_0/above,-0.9524/0.7143/p_1/left,-1.0714/-1.0714/p_2/below,1.2245/-0.9184/p_3/right}
  {\fill (\x,\y) circle (0.022);\node[\where] at (\x,\y) {\(\label\)};}
 \node at (.15,.2) {\(\Kzero\)};
\end{tikzpicture}
\caption{The symmetric octagon \(\Kzero\) (shaded) and the rational asymmetric
enclosure of Proposition~\ref{prop:upper} (dashed). The exact comparisons use
the coordinates and gauge values in the text.}
\label{fig:enclosure}
\end{figure}

\section{A complete reduction of the centered problem}\label{sec:reduction}
We now give the continuous-to-finite argument for \(W(\Kzero)\). This is
the load-bearing completeness step in the computation.

\begin{lemma}[Supporting strips]\label{lem:strips}
In computing \(W(K)\) for any origin-symmetric planar convex body, it suffices
to use quadrilaterals
\[
 Q(a,b)=\{x:|a\cdot x|\le1,\ |b\cdot x|\le1\},
 \qquad a,b\in\partial K^\circ,\quad a,b\text{ independent}.
\]
\end{lemma}
\begin{proof}
Fix independent edge directions \(e,f\), and let \(\alpha,\beta\) be their
dual coordinates: \(x=\alpha(x)e+\beta(x)f\). Write the parallelogram as
\[
 P=\{\alpha e+\beta f:|\alpha|\le h,\ |\beta|\le k\},\qquad h,k>0.
\]
Containment of \(K\) is equivalent to
\(h\ge\max_{x\in K}|\alpha(x)|\) and
\(k\ge\max_{x\in K}|\beta(x)|\).
The total gauge of its vertices is
\[
 2\{N_K(he+kf)+N_K(he-kf)\}.
\]
It is separately convex and even in \(h\) and \(k\), using \(N_K(-x)=N_K(x)\).
An even convex function is nondecreasing on the nonnegative half-line.
Decrease each coordinate bound to the displayed maximum. Containment is
preserved and cost cannot increase. Dividing the dual forms by these positive
maxima gives the required supporting normals in \(\partial K^\circ\).
\end{proof}

Let \(J(x,y)=(y,-x)\), and interpret polar indices modulo eight.
Changing either normal's sign or exchanging the normals leaves \(Q(a,b)\)
unchanged. Every unoriented normal has a representative on the half-boundary
\(l_0l_1l_2l_3l_4\), where \(l_4=-l_0\). Thus we use
\begin{equation}\label{eq:domains}
 a=l_i+t(l_{i+1}-l_i),\quad b=l_j+s(l_{j+1}-l_j),\qquad 0\le i\le j\le3,
\end{equation}
with \((t,s)\in[0,1]^2\) for \(i<j\), and \(0\le t\le s\le1\) for \(i=j\).
These are six squares and four triangles, covering every independent pair.
Counterclockwise order gives \(D=\det(a,b)\ge0\); actual enclosures have
\(D>0\). On squares \(D\) is bilinear, so its corner values also prove
nonnegativity by bilinear interpolation. On same-edge triangles its mixed
coefficient vanishes and corner checking suffices. Parameters with \(D=0\)
do not define enclosures. They are retained in the closed parameter domains
because there \(n-CD=n\ge0\); the polynomial inequality remains valid without
dividing by zero.

Put \(u=J(b-a)\), \(v=J(a+b)\). Direct substitution gives the vertices
\(\pm u/D,\pm v/D\), and hence
\begin{equation}\label{eq:costratio}
 \Phi_{\Kzero}(Q(a,b))=
 \frac{2\{\max_r l_r\cdot u+\max_z l_z\cdot v\}}{D}.
\end{equation}
The vectors \(u,v\) are affine in \(t,s\). For each ordered pair
\((r,z)\in\{0,\ldots,7\}^2\), intersect the domain with
\begin{equation}\label{eq:activecell}
 l_r\cdot u\ge l_k\cdot u,\qquad l_z\cdot v\ge l_k\cdot v
 \quad(0\le k\le7).
\end{equation}
This defines a closed rational polygon, called an active-gauge cell. It has
numerator \(n=2(l_r\cdot u+l_z\cdot v)\), affine in \(t,s\).
Cells are indexed by their domain and active pair; coincident cell descriptions
are allowed, and boundary edges retain their cell orientations.

\begin{lemma}[Cell coverage and boundary minima]\label{lem:coverage}
The closed positive-area active-gauge cells cover every domain in
\eqref{eq:domains}. For any \(C>0\), to prove \(n-CD\ge0\) on every such
cell, it suffices to check its boundary edges.
\end{lemma}
\begin{proof}
Remove the finitely many proper tie lines, meaning equality loci of two
competing gauge forms that are genuine lines, rather than empty loci or
identities throughout the domain. Every remaining interior point has maximizers on a neighborhood, so
belongs to a positive-area cell. Every point of the closed domain is a limit
of these generic points. Finitely many closed cells are involved; a single
cell recurs along a subsequence and contains the limit. Identically equal
forms cause duplicate cells and do not remove a generic open region.

On a cell, \(F_C=n-CD\) is affine minus a bilinear polynomial. If its mixed
coefficient is nonzero, its Hessian has zero diagonal and two eigenvalues of
opposite signs, so it has no interior local minimum. If the mixed coefficient
is zero, \(F_C\) is affine and has a boundary minimum. Compactness now gives
the assertion. Lower-dimensional ties and domain boundaries are included in
the closures just proved to be covered.
\end{proof}

On an edge \((t,s)=A+z(B-A)\), \(0\le z\le1\), the polynomial \(F_C\) is
an exact rational quadratic \(c_0+c_1z+c_2z^2\). Its minimum is found at the
endpoints, and also at \(-c_1/(2c_2)\) when \(c_2>0\) and that point is in
\((0,1)\). This supplies exact predicates for every finite check. The active
forms remain valid on the closed cell, so no midpoint tie or endpoint switch
requires a numerical choice. In a line-arrangement implementation, checking
dominance at both segment endpoints gives the same conclusion by affinity.

\section{The exact centered minimum}\label{sec:exact}
The following finite certificate applies the preceding reduction to
\eqref{eq:polar}. Its rational cell vertices and all edge numerator and
determinant coefficients are provided in the accompanying
\nolinkurl{data/CENTERED_CERTIFICATE.json}. The exact programs reconstruct
the cells from \eqref{eq:activecell}; the list is not assumed to be complete
merely from its length.

\begin{lemma}[Finite certificate]\label{lem:certificate}
The ten domains have 30 positive-area active-gauge cells and 108 oriented
cell-edge occurrences. At threshold \(T=273/50\), precisely two edge
occurrences fail \(n-TD\ge0\). Both are the same geometric edge in domain
\((i,j)=(1,3)\), with opposite orientations. They have active pairs
\((r,z)=(2,1),(3,1)\). Parameterized as
\begin{equation}\label{eq:critical}
 (t,s)=(1-7w/12,w),\qquad 0\le w\le1,
\end{equation}
both descriptions give
\begin{equation}\label{eq:criticalpolys}
 n(w)=\frac{16}{3}+\frac7{24}w,\qquad
 d(w)=\frac56+\frac7{16}w-\frac{49}{192}w^2.
\end{equation}
Every other oriented edge satisfies \(n-TD\ge0\).
\end{lemma}
\begin{proof}[Exact finite verification]
For each of the ten domains and 64 active pairs, clip by the sixteen affine
inequalities in \eqref{eq:activecell}, retain the closed cells of positive
area, and list every cyclic boundary edge. All vertices are rational.
On each edge calculate the minimum of \(n-TD\) by the endpoint and stationary
tests above. The resulting complete table is shown in
Table~\ref{tab:certificate}; the last column excludes only the two occurrences
of \eqref{eq:critical}. Its entries are strictly positive. The two excluded
edge restrictions are obtained by direct substitution in
\eqref{eq:costratio}, giving \eqref{eq:criticalpolys}. The exact programs and
the serialized cells and edge quadratics permit this finite enumeration to
be inspected and reproduced using rational arithmetic.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Complete ten-domain certificate. Edges are counted with their cell
orientations. In each same-edge triangle, the four indexed cells describe
two regions twice: \(l_i\cdot u=l_{i+1}\cdot u\) identically since
\(u=(s-t)J(l_{i+1}-l_i)\). Thus the 30 indexed cells describe 22 distinct
regions. The minimum in the last column is for \(n-(273/50)D\) over
all noncritical edges in that row.}
\label{tab:certificate}
\begin{tabular}{@{}ccrrc@{}}\toprule
\(i\)&\(j\)&Cells&Edges&Minimum noncritical margin\\\midrule
0&0&4&14&\(81/160\)\\
0&1&3&12&\(79/1200\)\\
0&2&3&10&\(79/1200\)\\
0&3&2&8&\(22/75\)\\
1&1&4&14&\(153/100\)\\
1&2&2&8&\(22/75\)\\
1&3&3&10&\(1559/54600\)\\
2&2&4&14&\(47/60\)\\
2&3&1&4&\(79/1200\)\\
3&3&4&14&\(607/300\)\\\midrule
\multicolumn{2}{@{}l}{Total}&30&108&\\\bottomrule
\end{tabular}
\end{table}

The critical segment \eqref{eq:critical} is precisely the tie line
\((l_2-l_3)\cdot u=0\), the common boundary of active cells \((2,1)\)
and \((3,1)\). This explains its two opposite orientations in the certificate.
Along it \(u\) is a positive multiple of \((4/5,-3/5)\), a vertex of
\(\Kzero\); the optimal corner \(u/D\) therefore lies on that vertex ray.

\begin{proposition}\label{prop:centered}
The centered minimum for \(\Kzero\) is
\(W(\Kzero)=\gam=(134+4\sqrt{1110})/49\), and is attained.
\end{proposition}
\begin{proof}
Write \(\rho=\sqrt{1110}\) and \(w_*=4(\rho-32)/7\). Then
\(0<w_*<1\), \(109/20<\gam<273/50\), and exact coefficient comparison gives
\begin{equation}\label{eq:square}
 n(w)-\gam d(w)=\frac{49\gam}{192}(w-w_*)^2.
\end{equation}
For example, \(49\gam^2-268\gam+4=0\), and expanding the right side verifies
all three coefficients of \eqref{eq:square}. The concave polynomial \(d\)
has positive endpoint values \(5/6\) and \(65/64\), so is positive throughout
the segment. Its exact cost minimum is consequently \(\gam\).

All other cell edges pass the larger threshold \(T=273/50\) by
Lemma~\ref{lem:certificate}. Since \(D\ge0\), they also pass \(\gam\).
Lemma~\ref{lem:coverage} therefore proves \(W(\Kzero)\ge\gam\).
This uses the complete finite certificate; the single square identity does
not establish the global lower bound by itself.

For the upper bound choose supporting normals
\begin{equation}\label{eq:attainment}
 a_* = ((34-\rho)/4,-1),\qquad b_*=(1,(\rho-33)/3).
\end{equation}
They belong to the polar edges \(l_1l_2,l_3l_4\), at parameters
\((35-\rho)/3\) and \(w_*\), respectively. Their determinant is
\[
 D_*=(67\rho-2220)/12>0.
\]
For \(u=J(b_*-a_*)\), \(v=J(a_*+b_*)\), the maximizing forms are
\(l_2\) (also \(l_3\)) for \(u\), and \(l_1\) for \(v\).
Substitution in \eqref{eq:costratio} gives numerator \(\rho/6\) and cost
\[
 \frac{\rho/6}{(67\rho-2220)/12}=\frac{134+4\rho}{49}=\gam.
\]
Thus \(Q(a_*,b_*)\) attains the lower bound.
\end{proof}

\section{All centrally symmetric finite enclosures}\label{sec:symmetric}
\begin{lemma}[Recentering]\label{lem:recentering}
Let \(K=-K\) and let \(P=z+R\), \(R=-R\), be a centrally symmetric
polygon containing \(K\). Then \(R\) contains \(K\) and
\(\Phi_K(R)\le\Phi_K(P)\).
\end{lemma}
\begin{proof}
For \(x\in K\), both \(x-z\) and \(-x-z\) belong to \(R\).
Symmetry gives \(x+z\in R\), and averaging gives \(x\in R\).
For each opposite vertex pair \(\pm u\) of \(R\), convexity and evenness give
\[
 N_K(z+u)+N_K(z-u)=N_K(u+z)+N_K(u-z)\ge2N_K(u).
\]
Sum over the pairs. Translation preserves actual extreme vertices.
\end{proof}

Every actual extreme vertex \(p\) of a polygon containing \(K\) satisfies
\(N_K(p)\ge1\). Otherwise \(p\) lies in the interior of \(K\), hence in
the interior of the enclosing polygon, a contradiction. A full-dimensional
centrally symmetric polygon has an even number of vertices, at least four.
If it has at least six, its cost is at least six. If it has four,
Lemma~\ref{lem:recentering} bounds its cost below by \(W(K)\).
For \(K=\Kzero\), Proposition~\ref{prop:centered} gives
\(S(\Kzero)=W(\Kzero)=\gam<6\). Proposition~\ref{prop:upper} and
\eqref{eq:rationalgap} now prove Theorem~\ref{thm:main}.

\section{A smooth strictly convex example}\label{sec:smooth}
Let \(p=8192\), and define
\begin{equation}\label{eq:smoothnorm}
 N_p(x,y)=\big[(x+y/4)^p+(x/4+y)^p+(x/2-y)^p+(x-y/3)^p\big]^{1/p}.
\end{equation}
Set \(K_p=\{(x,y):N_p(x,y)\le1\}\).
The exponent is even, so this is the \(\ell_p\) norm of the vector of four
linear forms.

\begin{theorem}\label{thm:smooth}
The body \(K_p\) is origin-symmetric and strictly convex, with a
\(C^\infty\) boundary. Its norm is smooth off the origin, and
\(V(K_p)<S(K_p)\le W(K_p)\).
\end{theorem}
\begin{proof}
The map to the four linear forms is injective; its first two coordinates
already are independent. Strict convexity of \(\ell_p\) implies strict
convexity of \(K_p\). The polynomial \(F=N_p^p\) is positive off the origin
by injectivity, so \(N_p=F^{1/p}\) is smooth there. Euler's homogeneous-polynomial
identity gives \((x,y)\cdot\nabla F=pF=p\) on \(F=1\). Thus the gradient
does not vanish on the curve \(\{F=1\}\), whose smoothness follows from the
implicit function theorem.

Put \(c=4^{1/8192}\) and \(C=109/20\). The maximum and \(\ell_p\) norm
comparisons give
\[
 N_{\Kzero}\le N_p\le cN_{\Kzero},\qquad K_p\subset\Kzero\subset cK_p.
\]
The rational quadrilateral of Proposition~\ref{prop:upper} contains \(K_p\)
and has \(N_p\)-cost at most \(cU\). Conversely, if a centered quadrilateral
contains \(K_p\), its dilation by \(c\) contains \(\Kzero\); its
\(N_{\Kzero}\)-cost is at most \(c\) times its original \(N_p\)-cost.
Hence
\begin{equation}\label{eq:transport}
 V(K_p)\le cU,\qquad W(K_p)\ge C/c.
\end{equation}
The required strict comparison is \(c^2<C/U\). It follows exactly from
\[
 \frac CU=\frac{245686}{245575},\qquad c^2=2^{1/2048},
\]
and the binomial estimate
\begin{align*}
 \left(1+\frac{111}{245575}\right)^{2048}
 &>1+2048\frac{111}{245575}
       +\binom{2048}{2}\left(\frac{111}{245575}\right)^2\\
 &=\frac{141959547313}{60307080625}>2.
\end{align*}
Thus \(cU<C/c<C<6\). Every symmetric quadrilateral, with any center,
costs at least \(C/c\) by recentering and \eqref{eq:transport}; every
symmetric polygon with at least six vertices costs at least six.
Therefore \(S(K_p)\ge C/c>cU\ge V(K_p)\).
\end{proof}

\section{Scope, further extensions, and assurance}
\paragraph{Scope and further directions.}
The unrestricted index allows all finite enclosures; symmetric competitors
may have any finite number of actual vertices and any center.
We determine \(W(\Kzero)\) exactly and give strict upper bounds for
\(V(\Kzero)\) and \(V(K_p)\), without determining either unrestricted value.
Minimal counterexample complexity, unrestricted optimizer classification and
the sharp planar maximum are separate questions.

\paragraph{Research standard, status and verification.}
Preparation follows AIM-R v2.6 Accepted \cite{AIMR}; the results retain
candidate status. The proof combines the continuous coverage argument in
Section~\ref{sec:reduction}, exact rational finite enumeration and the explicit
quadratic-field identity in Section~\ref{sec:exact}. Adversarial AI review
examined the proof components and supplied a separately derived exact centered
benchmark. Claude (Anthropic) performed adversarial full-manuscript review,
a separate fresh-context exposition reconstruction audit, and an independent
implementation of the exact cell enumeration. Required reproduction and
exposition repairs were closed before this edition. Multiple exact implementations
agree on the complete finite predicates. The code, Python integer/rational arithmetic and written coverage
arguments are material trust inputs. No qualified human mathematical
examination is documented, and the results have not been formalized.

\paragraph{AI assistance and actual human assessment.}
OpenAI GPT systems assisted with construction, mathematical derivation,
programming, literature assessment and exposition; ChatGPT (OpenAI) supplied
adversarial component review and the exact centered-value derivation.
Claude supplied the final manuscript review and separate exposition audit.
The accompanying report records actual scopes, exposure and revision lineage.
Robert Barritz selected the target, directed its scope and review process,
and retains responsibility for release decisions and corrections.

\paragraph{Tools and computational resources.}
The decisive checks use the Python standard library, exact rational arithmetic
and arithmetic in \(\mathbb Q(\sqrt{1110})\). Numerical local optimization
with NumPy and SciPy was used for discovery only. Decisive reproduction needs
no numerical optimizer, external AI service, network or specialized hardware;
the report gives the tested routes and measured local costs.

\paragraph{Reproducibility and supporting material.}
The accompanying \nolinkurl{PLANAR_SYMMETRY_BREAKING_SUPPORT_V1_20261028.zip}
contains the exact article, sources, finite certificate, code, claim-to-proof
map and \emph{Verification and Reproducibility Report}, version 1
(\nolinkurl{PLANAR_SYMMETRY_BREAKING_REPORT_V1_20261028.pdf}).
Start with \nolinkurl{README.txt}; it separates integrity checking from full
exact reproduction. Essential completeness and finite-to-continuous arguments
are given above.

\paragraph{Reuse and declarations.}
Original article text and original project support are offered under
CC0 1.0 Universal; cited third-party works retain their own rights.
Provenance and applicable notices are identified in the support.

\paragraph{Corrections.}
Reports may be submitted through \url{https://tally.so/r/XxVr7O}, identifying
the edition and affected statement. Released editions will be preserved and
substantive corrections linked to the versions they affect. The author retains
correction responsibility under the AIM-R process.


\begin{thebibliography}{9}
\bibitem{BL} K. Bezdek and A. E. Litvak,
\emph{On the vertex index of convex bodies},
Advances in Mathematics \textbf{215} (2007), 626--641.
\href{https://doi.org/10.1016/j.aim.2007.04.016}{doi:10.1016/j.aim.2007.04.016}.
Public manuscript: \href{https://arxiv.org/abs/1110.4334v1}{arXiv:1110.4334v1}.
\bibitem{GL} E. D. Gluskin and A. E. Litvak,
\emph{Asymmetry of convex polytopes and vertex index of symmetric convex bodies},
Discrete \& Computational Geometry \textbf{40} (2008), 528--536.
\href{https://doi.org/10.1007/s00454-008-9075-9}{doi:10.1007/s00454-008-9075-9}.
\bibitem{Hexagon} R. Barritz,
\emph{The vertex index of the affine-regular hexagon}, preprint, version 1,
28 October 2026.
\href{https://doi.org/10.5281/zenodo.23733326}{doi:10.5281/zenodo.23733326}.
\bibitem{AIMR} R. Barritz,
\emph{AI Assisted Mathematical Research Public Release Standard
(AIM-R Standard), v2.6 Accepted}, 22 October 2026.
\href{https://doi.org/10.5281/zenodo.23575097}{doi:10.5281/zenodo.23575097}.
\end{thebibliography}
\end{document}